\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Navier--Stokes: A Nonexplosive Alternative},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Navier--Stokes: A Nonexplosive Alternative}
\author{}
\date{}

\DeclareUnicodeCharacter{00A7}{\S{}}
\DeclareUnicodeCharacter{03C9}{\ensuremath{\omega}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}
\DeclareUnicodeCharacter{222B}{\ensuremath{\int}}
\DeclareUnicodeCharacter{2207}{\ensuremath{\nabla}}
\DeclareUnicodeCharacter{03C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{21D2}{\ensuremath{\Rightarrow}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2202}{\ensuremath{\partial}}
\DeclareUnicodeCharacter{00BD}{\ensuremath{\frac12}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{221E}{\ensuremath{\infty}}
\DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
\DeclareUnicodeCharacter{00B2}{\textsuperscript{2}}
\DeclareUnicodeCharacter{00B3}{\textsuperscript{3}}
\DeclareUnicodeCharacter{207A}{\textsuperscript{+}}
\DeclareUnicodeCharacter{207B}{\textsuperscript{-}}
\DeclareUnicodeCharacter{1D40}{\textsuperscript{T}}
\DeclareUnicodeCharacter{1D56}{\textsuperscript{p}}
\DeclareUnicodeCharacter{1D50}{\textsuperscript{m}}
\DeclareUnicodeCharacter{2081}{\textsubscript{1}}
\DeclareUnicodeCharacter{209C}{\textsubscript{t}}
\begin{document}
\begin{titlepage}
\centering
\includegraphics[page=5,width=\linewidth,height=0.96\textheight,keepaspectratio]{Navier_Stokes_Figures.pdf}
\end{titlepage}

\maketitle

Virgil Lee Gattenby

Edition note: the cover retains its original 11 September 2026 artwork
date. This edition revises the 20 September rewrite; the accepted cover
was preserved on 5 October 2026.

Full rewrite · Locked edition 1.1 · 5 October 2026

``A fundamental problem in analysis is to decide whether such smooth,
physically reasonable solutions exist for the Navier-Stokes equations.''
--- Charles L. Fefferman {[}1{]}

\subsection{Abstract}\label{abstract}

This paper develops a signed vorticity ledger for the three-dimensional
incompressible Navier--Stokes equations and connects it to an executable
MATHIC score. Positive stretching, compressive stretching, viscosity and
the signed residual remain visible. For externally forced flow, the
additional channel is the pairing of vorticity with the curl of the
force. The resulting One-Tension identity reduces exactly to the
unforced formula; spatially addressed balances retain the transfer terms
introduced by localization.

The mathematical account is accompanied by a historical finite
calibration, a 35-step diagnostic corridor, exact symbolic field
fixtures and a checked viscosity-rescaling subset. The new score
executes declared operations from supplied fields and committed
predecessor states. These records establish specific algebraic and
computational results. The remaining analytic task is a
resolution-uniform bound strong enough to enter classical continuation
theory.

\textbf{Claim boundary: the local accounting identity is established;
global three-dimensional regularity remains open.}

\subsection{Table of contents}\label{table-of-contents}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The problem, and which branch this paper pursues
\item
  The trouble with stretching
\item
  A balanced account: the classical enstrophy ledger
\item
  Addressing the interaction: VPA as an audit protocol
\item
  The One-Tension local theorem
\item
  The finite fixture: useful evidence, carefully fenced
\item
  Smoothness is a long-term relationship
\item
  Relation to the September 2026 forced-blowup construction
\item
  Discussion: what the framework contributes and what it still owes
\item
  Methodological note on human-AI work
\item
  References
\end{enumerate}

Appendices: formula progression and evidence crosswalk; reproduction and
assumptions.

Closing records: Reference activation index; Claim map; Manuscript
status.

\subsection{1. The problem, and which branch this paper
pursues}\label{the-problem-and-which-branch-this-paper-pursues}

For an incompressible fluid, let velocity be \(u(x,t)\), pressure
\(p(x,t)\), viscosity \(\nu > 0\), and external force \(f(x,t)\). The
equations are

\[\partial_{t}u + (u \cdot \nabla)u = - \nabla p + \nu\Delta u + f,\quad\quad\nabla \cdot u = 0.\]

The official problem distinguishes global smoothness in the unforced
setting from breakdown under the permitted forcing hypotheses {[}1{]}.
Those quantifiers matter. A forced singular flow would not show that
every unforced flow becomes singular, and an identity valid along a
smooth flow would not show that smoothness lasts forever.

The question pursued here is whether the stretching account can be made
sufficiently explicit to support a uniform estimate for the unforced
smooth-flow branch. We also formulate the account with forcing, so that
the same definitions can inspect supplied forced fields without silently
discarding their input. Mathematics is occasionally generous enough to
let both sides of an argument be interesting.

The original NS ANEA paper supplied the unforced ledger, a local
One-Tension theorem and a finite diagnostic. The present formulation
brings those elements together with the forced-vorticity extension,
explicit localization transfer and the R3 executable score. MATHIC
denotes the formula catalogue, typed operations, state transitions and
associated evidence. TRYX supplies the Value--Perception--Action cycle;
ENAID supplies the addressed organizational framework. Their
implementation is described where it becomes operational, rather than
being asked to carry an argument by name alone.

The source literature is the fifteen-entry bibliography retained from
the locked edition. Its Clay status entry records an access date of 11
September 2026 {[}2{]}. The comparison with the September preprint
{[}3{]} uses the admitted source and its recorded equation locator; it
is not an announcement of a later institutional decision. Section 8
states precisely which part of that comparison was computed.

\textbf{Reference activation.} {[}1{]} and {[}2{]} establish the
official problem and historical status context; {[}3{]} supplies the
forced-construction comparison. None verifies the local theorem proved
in §5.

\subsection{2. The trouble with
stretching}\label{the-trouble-with-stretching}

``The phenomenon of vortex stretching has frustrated all attempts to
date'' --- Terence Tao {[}4{]}, discussing vorticity transport.

The difficulty becomes visible after taking curl. Define

\[\omega = \nabla \times u,\quad\quad S = \frac{1}{2}\left( \nabla u + \nabla u^{\mathsf{T}} \right).\]

Then the forced vorticity equation is

\[\partial_{t}\omega + (u \cdot \nabla)\omega = (\omega \cdot \nabla)u + \nu\Delta\omega + \nabla \times f.\]

When \(f = 0\), the last term vanishes and the original unforced
equation is recovered. The symmetric strain \(S\) controls the scalar
stretching contribution \(\omega^{\mathsf{T}}S\omega\). The
antisymmetric part of the velocity gradient annihilates the vorticity
vector, so stretching is governed by the symmetric strain. Its
contribution to the scalar product is zero.

Viscosity damps vorticity gradients. Stretching can amplify vorticity
when its direction aligns with an extensional strain direction. The
trouble with stretching is not that it stretches; it is that three
dimensions give it somewhere to go.

\includegraphics[page=1,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{Navier_Stokes_Figures.pdf}

\emph{Figure 1. Local vortex-stretching geometry, retained from locked
NS ANEA V2. The illustration explains alignment and amplification; it is
not a computed fluid solution.}

Constantin and Fefferman showed that suitable coherence in the direction
of vorticity can deplete the nonlinear mechanism under their hypotheses
{[}5{]}. This gives geometric organization a precise role in regularity
theory. It does not supply those hypotheses for the construction in this
paper.

Beale, Kato and Majda identify a vorticity criterion for breakdown of
smooth three-dimensional Euler solutions {[}6{]}. Euler and
Navier--Stokes have different equations and regularity theories; the
reference is an analogy about what vorticity can reveal, not a
transferred Navier--Stokes theorem. If smoothness fails, vorticity is
not a decorative witness.

Viscosity is quite willing to smooth things over. Vortex stretching is
less interested in reconciliation.

\textbf{Reference activation.} {[}4{]} is exposition, {[}5{]} is a
geometric regularity result under stated assumptions, and {[}6{]} is an
Euler breakdown criterion. Their roles remain distinct.

\subsection{3. A balanced account: the classical enstrophy
ledger}\label{a-balanced-account-the-classical-enstrophy-ledger}

Take either a periodic domain \(\Omega\), or \(\mathbb{R}^{3}\) with
sufficient decay to justify the integrations below. Assume a smooth
incompressible solution, finite displayed integrals and differentiation
under the integral sign. A bounded-domain treatment requires boundary
conditions that actually remove the relevant fluxes; otherwise those
terms must be retained. All unqualified integrals in the ledger are over
\(\Omega\).

Multiplying the vorticity equation by \(\omega\), integrating and using
incompressibility gives

\[\frac{1}{2}\frac{d}{dt} \parallel \omega \parallel_{2}^{2} + \nu \parallel \nabla\omega \parallel_{2}^{2} = \int\omega^{\mathsf{T}}S\omega\, dx + \int\omega \cdot (\nabla \times f)\, dx.\]

Write \(E(t) = \frac{1}{2} \parallel \omega(t) \parallel_{2}^{2}\). The
left side contains its derivative and viscous dissipation. On the right,
stretching and forcing can each add or remove enstrophy. Keeping their
signs is essential. Set

\[q = \omega^{\mathsf{T}}S\omega = q_{+} - q_{-},\quad\quad q_{+} = \max(q,0),\quad\quad q_{-} = \max( - q,0).\]

and define

\[A^{+} = \int q_{+}\, dx,\quad\quad A_{stretch}^{-} = \int q_{-}\, dx,\quad\quad D = \int{|\nabla\omega|}^{2}\, dx,\]

The force channel is

\[F_{\omega} = \int\omega \cdot (\nabla \times f)\, dx.\]

Split this integrated pairing into its two signs:

\[F_{\omega}^{+} = \max\left( F_{\omega},0 \right),\quad\quad F_{\omega}^{-} = \max\left( - F_{\omega},0 \right),\quad\quad F_{\omega} = F_{\omega}^{+} - F_{\omega}^{-}.\]

The stretching split occurs pointwise before integration; the force
split occurs after integration. These are different operations and
cannot be interchanged merely because their notation looks similar. A
large force magnitude alone says nothing about the sign of its vorticity
pairing. A smooth gradient force has zero curl and can therefore have
zero \(F_{\omega}\) without being zero as a field.

The forced signed Action is

\[\Delta A_{f} = A^{+} - A_{stretch}^{-} - \nu D + F_{\omega}^{+} - F_{\omega}^{-} = \frac{1}{2}\frac{d}{dt} \parallel \omega \parallel_{2}^{2}.\]

For \(f = 0\), this becomes the original residual

\[\Delta A = A^{+} - A_{stretch}^{-} - \nu D = \frac{dE}{dt}.\]

The name ``Action'' identifies a place in the accounting protocol. It
does not add a physical term to the Navier--Stokes equations. Positive
stretching, compression, viscosity and the surviving remainder are kept
separately visible so that later estimates have an explicit target.

Leray's weak-solution construction supplies the classical finite-energy
baseline {[}7{]}. That baseline does not, by itself, settle higher
regularity. Constantin's observation that the mathematical theory ``is
incomplete and requires cut-offs'' {[}8{]} is particularly pertinent to
any calculation indexed by resolution. Exactness after projection must
not be confused with control of the limit.

This sounds modest because it is modest. The moment a bookkeeping
definition is asked to do the work of an a priori estimate, the paper
has borrowed money from a theorem it does not yet own.

\textbf{Reference activation.} {[}7{]} supplies the weak-energy
background; {[}8{]} motivates keeping approximation defects visible.

\subsection{4. Addressing the interaction: VPA as an audit
protocol}\label{addressing-the-interaction-vpa-as-an-audit-protocol}

The address carried by a comparison is

\[\alpha = (N,x,phase,orientation,scale).\]

The local audit cycle is

\[V \rightarrow P \rightarrow A \rightarrow V^{\prime}.\]

Value holds the state under examination. Perception performs the
declared comparison. Action commits the result, including its residual,
and hands that result to the next Value. The address identifies where
and at what scale the comparison is made. These are roles in an audit
protocol, not new physical dimensions.

\includegraphics[page=2,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{Navier_Stokes_Figures.pdf}

Figure 2. Addressed audit cell. Retained from locked NS ANEA V2. The
phase coordinate belongs to the address; the triangular orientation
distinguishes the audit roles and does not assert a new physical
identification.

The residual belongs to the committed Action. A calculation may not use
a partially evaluated result as a successor state before the declared
frame commits. Nor may it balance one scale against a convenient term
from another address without declaring the relation. Kato's
function-space framework {[}9{]} illustrates why those declarations must
eventually become precise analytic hypotheses. The scale parameter is
not impressed by a million successful examples.

\subsubsection{4.1 Local balances need their
transfer}\label{local-balances-need-their-transfer}

For a smooth nonnegative physical-space weight \(\chi_{\alpha}(x,t)\),
define

\[E_{\alpha}(t) = \frac{1}{2}\int\chi_{\alpha}{|\omega|}^{2}\, dx.\]

The exact localization contribution is

\[L_{\alpha} = \frac{1}{2}\int\left( \partial_{t}\chi_{\alpha} + u \cdot \nabla\chi_{\alpha} + \nu\Delta\chi_{\alpha} \right){|\omega|}^{2}\, dx.\]

Here Aα⁺ = ∫χα max(q,0) dx, A⁻stretch,α = ∫χα max(−q,0) dx, Dα =
∫χα\textbar∇ω\textbar² dx, and Fω,α = ∫χα ω·curl f dx. All integrals use
the declared domain.

With weighted stretching, dissipation and force channels, the balance
reads

\[\frac{dE_{\alpha}}{dt} = A_{\alpha}^{+} - A_{stretch,\alpha}^{-} - \nu D_{\alpha} + F_{\omega,\alpha} + L_{\alpha}.\]

This formula follows from the product rule, transport integration by
parts and the weighted viscous integration by parts under the same
boundary assumptions. The term \(L_{\alpha}\) keeps the derivatives of
the weight. Erasing it changes the equation.

For a Fourier, Galerkin, Littlewood--Paley or filtered address, the
transfer or commutator must instead be derived for the chosen operator.
The declared account has the form

\[\Delta A_{f}(\alpha) = A^{+}(\alpha) - A_{stretch}^{-}(\alpha) - \nu D(\alpha) + F_{\omega}(\alpha) + C_{\alpha}.\]

Here \(C_{\alpha} = L_{\alpha}\) for the physical-space weights above. A
spectral \(C_{\alpha}\) is not supplied by copying this expression into
a new notation. No general spectral commutator estimate is established
here.

The executed partition uses the periodic cube
\(\lbrack 0,2\pi\rbrack^{3}\), unit viscosity and

\[\chi_{0}(y) = \frac{1}{2}\left( 1 + \cos 2y \right) = \cos^{2}y,\quad\quad\chi_{1}(y) = \frac{1}{2}\left( 1 - \cos 2y \right) = \sin^{2}y.\]

For the growing F4 shear flow at time zero, the local transfers are
\(L_{0} = - 2\pi^{3}\) and \(L_{1} = 2\pi^{3}\). Their sum vanishes, but
each local account needs its own contribution. The weighted balances
reconstruct the global quantities only after those transfers are
included. An account may balance across the room while something is
still being carried between the tables.

\textbf{Reference activation.} {[}9{]} supplies the strong-solution and
function-space context, not a proof of VPA. The cutoff caution in
{[}8{]} also applies to the distinction between physical localization
and an unproved projected estimate.

\subsection{5. The One-Tension local
theorem}\label{the-one-tension-local-theorem}

For the unforced residual, write
\(\Delta A^{\pm} = \max( \pm \Delta A,0)\). Then
\(\Delta A = \Delta A^{+} - \Delta A^{-}\).

\textbf{Theorem 1 --- One-Tension Action Accounting.} Let the three
unforced channels at the declared comparison be finite and let
\(\Delta A = A^{+} - A_{stretch}^{-} - \nu D\). Then

\[A^{+} + \Delta A^{-} = A_{stretch}^{-} + \nu D + \Delta A^{+}.\]

\textbf{Proof.} Equate the definition of \(\Delta A\) with its
positive-negative decomposition and rearrange. No estimate is used.
\(\square\)

The forced version retains both force signs. Define

\[\Delta A_{f}^{+} = \max\left( \Delta A_{f},0 \right),\quad\quad\Delta A_{f}^{-} = \max\left( - \Delta A_{f},0 \right).\]

\textbf{Theorem 2 --- Forced One-Tension Accounting.} For finite
channels defined in §3,

\[A^{+} + F_{\omega}^{+} + \Delta A_{f}^{-} = A_{stretch}^{-} + \nu D + F_{\omega}^{-} + \Delta A_{f}^{+}.\]

\textbf{Proof.} Substitute
\(\Delta A_{f} = \Delta A_{f}^{+} - \Delta A_{f}^{-}\) into the signed
Action definition and move its negative terms to the opposite side.
\(\square\)

If \(f = 0\), then \(\nabla \times f = 0\), so

\[F_{\omega}^{+} = F_{\omega}^{-} = 0.\]

and

\[\Delta A_{f} = A^{+} - A_{stretch}^{-} - \nu D = \Delta A,\]

Theorem 2 therefore reduces exactly to Theorem 1. At an address, a
nonzero transfer remains part of the signed residual; applying the same
algebra requires carrying its sign as well. A vanishing force does not
grant permission to drop a nonzero localization term.

The local theorem says that the account can balance without deleting a
signed contribution. It does not say that the positive residual
vanishes, that stretching is bounded, or that concentration is
controlled. Equality is easy to obtain once the remainder is retained.
Exhaustion is harder. A balanced account does not imply that nobody is
still carrying something.

\subsubsection{5.1 What the retained Lean evidence
proves}\label{what-the-retained-lean-evidence-proves}

The MATHIC v7.3 algebraic successor imports the locked v7.2 modules and
adds sign-separated force channels, forced One-Tension, exact zero-force
reduction, transfer retention, neutral-transfer reduction and rejection
of a nonzero force channel as an unforced no-op. The retained Section 4
records contain the scalar build and axiom audit for the repaired
successor.

These are scalar algebraic results. They do not formalize the PDE
integrations by parts, the full localization derivation, spectral
commutator estimates or the external blowup proof. The present rewrite
preserves that verification record and performs no new Lean run. The
relevance of stretching geometry comes from the classical literature
{[}5{]}; the accounting identities are proved above.

\subsection{6. The finite fixture: useful evidence, carefully
fenced}\label{the-finite-fixture-useful-evidence-carefully-fenced}

A fixture should tell us what was exercised and what survived. It should
also tell us when to stop reading into the picture.

\subsubsection{6.1 The retained finite
calibration}\label{the-retained-finite-calibration}

The locked MATHIC v6 predecessor records amplitude \(A = 7\), viscosity
\(\nu = 1\), and the channel values

\[A^{+} = 820.87564089412,\quad\quad A_{stretch}^{-} = 134.87564089412,\]

\[\nu D = 588,\quad\quad\Delta A^{+} = 98,\quad\quad\Delta A^{-} = 0.\]

The corresponding arithmetic is

\[820.87564089412 = 134.87564089412 + 588 + 98.\]

The equality residual is zero while the positive remainder is 98. The
calibration therefore illustrates residual retention, not initial
exhaustion.

The predecessor also records the reflected update

\[E_{j + 1} = \max\left( E_{j} + \Delta A_{j},0 \right).\]

The stored 35-step corridor starts from a zero carrier, reaches its
recorded maximum at ordinal 17 and returns to zero at ordinal 34. The
figure is retained from that record; it is not a newly generated
simulation.

\includegraphics[page=3,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{Navier_Stokes_Figures.pdf}

Figure 3. Historical finite corridor from the locked v6 fixture, as
reproduced in NS ANEA V2. The plotted successor sequence tests
bookkeeping and return behavior. Its vertical scale must not be read as
a physical Navier--Stokes enstrophy measurement.

The replay asks legitimate implementation questions: whether signs
survive, whether the remainder is carried, and whether clipping occurs
at the declared stage. It does not establish a Galerkin limit or show
that every continuum flow returns to zero. One good encounter is not a
long-term relationship.

\subsubsection{6.2 From a saved witness to an executed
score}\label{from-a-saved-witness-to-an-executed-score}

The newer score admits supplied fields and computes or receives

\[\omega = \nabla \times u,\quad\quad S = \frac{1}{2}\left( \nabla u + \nabla u^{\mathsf{T}} \right),\quad\quad g = \nabla \times f,\]

It then evaluates the signed channels, residual and declared transfer.
Phase, orientation, scale and provenance stay attached to the address.
The earlier receipt score projected saved witnesses; R3 executes field
operations from input expressions and the committed predecessor. A
browser chart displays the execution records, while Python performs new
admitted inputs.

\subsubsection{6.3 Admitted inputs and typed
operations}\label{admitted-inputs-and-typed-operations}

The field carrier records three-component velocity and force, scalar
pressure, positive constant viscosity, physical time, the periodic
domain and source provenance. The implementation derives vorticity,
strain and curl-force from the input expressions. It admits the
restricted arithmetic and elementary-function grammar implemented in the
evaluator. Its supported fixture interval is \(0 \leq t \leq 1\).
Smoothness, integrability and the declared carrier remain mathematical
obligations; this implementation is not an unrestricted PDE solver.

The score first checks incompressibility, the momentum equation and
symbolic periodicity. Subsequent operations derive the vorticity
equation, integrate stretching and dissipation, integrate force pairing,
split its sign, form signed Action, and compare One-Tension and the
enstrophy derivative. Address operations then bind declared weights,
compute local channels, retain transfer and reconstruct the global
balance. The external input has a separate scaling carrier; unavailable
absolute fields are not replaced with zeros.

\subsubsection{6.4 Four synchronized component
scores}\label{four-synchronized-component-scores}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2045}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3939}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4015}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Component}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Executed role}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Returned evidence}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Atomic & Admission, differential fields and channel contributions &
Typed fields, channel values and source bindings \\
Micro & Spatial weights, local channels and retained transfer & Local
balance records and transfer guards \\
Macro & Signed Action, global balances and reconstruction & Exact
residuals and reconstructed quantities \\
Squadron & Cross-scale comparison and mutation audit & Localized
mismatch or consistency record \\
\end{longtable}

The table is the static four-staff explanation. Construction proceeds
from field operations through local and global quantities; Squadron
compares the available evidence. It cannot create a missing field or
repair another staff's result.

A component measure has one typed note or rest, denoted
T0{[}1\textbar1{]}, passing through Value, Perception and Action. Value
retains the committed predecessor. Perception evaluates the declared
operation. Action commits the complete frame only after all four
component returns are assembled. Each component reads the same
predecessor, so a partially evaluated member cannot become another
member's input within that frame.

An explicit Sigma relation declares the four-member co-evaluation frame.
Equal ordinal positions alone do not establish it. The host executes a
serialized bounded representation; this makes no claim about physically
simultaneous processors. Physical PDE time, ordinal progression and
display timing remain distinct. REST preserves a non-operation's score
position. MUTE preserves a missing or inapplicable return with its
reason. HOLD stops progression at an invalid input or mismatch.

Every performance has 18 frames and 72 component returns. Each carries
the source-note binding, typed address, operation, VPA record, state
hashes and result. The next frame consumes the actual committed
successor. No reflection, antipodal cancellation, swing or fold
operation is used by this specialization. The terminal carrier is
NSFieldState, not a scalar slogan or a TemplexOne claim.

\subsubsection{6.5 Exact fixture results}\label{exact-fixture-results}

For F0, F1, F2 and F4, the velocity has the form
\(u = \left( a(t)\sin y,0,0 \right)\), pressure is zero and the force is
\(f = \left( \left( a\prime(t) + a(t) \right)\sin y,0,0 \right)\).
Viscosity is one. F0 uses \(a = e^{- t}\), F1 and F4 use \(a = e^{t}\),
and F2 uses \(a = e^{- 2t}\). F3 uses the F0 velocity with a nonzero
gradient force and a matching pressure. The archived inputs specify
those fields exactly.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2273}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2576}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2576}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2576}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Input and time}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Enstrophy E}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Force pairing Fω}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Signed Action ΔAf}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
F0 at 0 & 2·π³ & 0 & -4·π³ \\
F1 at 0 & 2·π³ & 8·π³ & 4·π³ \\
F2 at 0 & 2·π³ & -4·π³ & -8·π³ \\
F3 at 0 & 2·π³ & 0 & -4·π³ \\
F4 at 0 & 2·π³ & 8·π³ & 4·π³ \\
F4 at 1/2 & 2·e·π³ & 8·e·π³ & 4·e·π³ \\
\end{longtable}

All listed field results have exactly zero global balance and
One-Tension residuals. F4 also reconstructs enstrophy, its derivative,
dissipation, force pairing, stretching and signed Action from the two
weighted parts. The extra F4 evaluation at time 1/2 produces changed
values, demonstrating that the score is not confined to displaying the
original saved fixture values.

These shear fixtures have zero stretching density. Their success
verifies the declared operations and input cases; it does not establish
arbitrary nonzero-stretching behavior, all possible input expressions or
universal continuum control. The old formula definitions remain broader
conditional mathematics, while the computation evidence remains attached
to its tested carrier.

\subsubsection{6.6 Validation and mechanism
controls}\label{validation-and-mechanism-controls}

The earlier receipt score projected saved witnesses. R3 computes field
operations from the source input and committed state; its execution path
does not read saved result JSON files. Validation freshly executes the
supplied input and compares the resulting operations, states, outputs,
provenance and checksums with the submitted performance.

The repaired standalone receipt validator checks nested digests
separately from semantic agreement. Missing or changed checksums fail;
re-signing a false semantic statement does not make that statement
valid. The archived test run accepts six baseline receipt performances
and passes eight integrity controls. Field tests pass 29
score/transcript negative controls and six execution checks. Four
controls for unused swing, reflection or cancellation operations have
explicit not-applicable dispositions. These counts describe different
test categories and are not independent theorem counts.

Mechanism checks include force deletion, reversal of the negative-force
sign, erased local transfer, invalid PDE input, lost provenance,
premature commit and an incorrect repeat source. Faults are located to a
score component, measure or receipt field. The fresh comparison uses the
separately organized existing evaluator, which shares SymPy and
primitive calculus routines; it is regression evidence rather than a
second proof system.

Trust is welcome. Receipts are forever.

The fixture evidence belongs to the exact declared inputs, evaluator and
transcript versions. No external reference is used to validate the old
synthetic corridor or to turn these new symbolic examples into a general
PDE theorem.

\subsection{7. Smoothness is a long-term
relationship}\label{smoothness-is-a-long-term-relationship}

``The discovery of any new bound, stronger than that provided by the
energy \ldots{} would have the significance of a major event.'' ---
Sergiu Klainerman, quoted by Terence Tao {[}10{]}

The local theorem tells us where the missing work lives. To enter global
regularity theory, the account needs a bound that survives refinement.
The same finite identity can hold at every resolution while its useful
constants grow beyond control.

A schematic target for the unforced flow is

\[|\int(\omega \cdot \nabla)u \cdot \omega\, dx| \leq (1 - \varepsilon)\nu \parallel \nabla\omega \parallel_{2}^{2} + C \parallel \omega \parallel_{2}^{2},\]

with \(\varepsilon > 0\) and \(C\) controlled for the relevant domain
and data, uniformly in the approximation. If this bound held for the
smooth solution class under consideration, the enstrophy equation would
imply

\[\frac{d}{dt} \parallel \omega \parallel_{2}^{2} \leq 2C \parallel \omega \parallel_{2}^{2}.\]

Grönwall would then control enstrophy on finite time intervals. The
first inequality is a research target, not a result proved here. Its
derivation and the required approximation and continuation steps remain
obligations; the estimate cannot be borrowed from the conclusion.

Serrin gives explicit spacetime-integrability conditions for regularity
{[}11{]}. Escauriaza, Seregin and Šverák establish the critical
\(L_{t}^{\infty}L_{x}^{3}\) endpoint for the unforced Cauchy problem
{[}12{]}. Foias and Temam describe Gevrey regularity, providing a
language for analyticity and spectral decay {[}13{]}. These results give
the program a destination. Their hypotheses are not supplied by a
successful fixture.

The open work has four linked parts:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Control the positive-stretching tail uniformly as resolution
  increases.
\item
  Derive and bound the projection or filter commutator rather than
  hiding it in an address.
\item
  Obtain coercive control with constants that survive the continuum
  passage.
\item
  Deduce a recognized continuation criterion for the specified solution
  class.
\end{enumerate}

At some point the argument has to pay its debt in a norm that survives
refinement.

Caffarelli, Kohn and Nirenberg prove partial regularity for suitable
weak solutions {[}14{]}. That conclusion restricts the possible singular
set; it does not eliminate it. Caffarelli's interview description, ``A
singularity appears and disappears, so if they exist they have a minimal
effect'' {[}15{]}, gives an accessible physical image of the
distinction. Small is not the same as absent.

\textbf{Research target --- Uniform Action Control.} Derive an estimate
for positive stretching and approximation defects, uniform across the
declared resolutions, that implies a classical regularity criterion for
the unforced three-dimensional equations. \textbf{Status: open.}

\textbf{Reference activation.} {[}10{]} supplies the discussion of scale
difficulty and the attributed observation; {[}11{]}--{[}13{]} supply
distinct regularity criteria and smoothness frameworks; {[}14{]} gives
partial regularity; {[}15{]} supplies commentary rather than a theorem.

\subsection{8. Relation to the September 2026 forced-blowup
construction}\label{relation-to-the-september-2026-forced-blowup-construction}

The admitted September 2026 preprint {[}3{]} reports a forced
construction with smooth compactly supported forcing, zero initial
velocity, bounded kinetic energy and unbounded velocity near a finite
terminal time. Its theorem is a source claim used for comparison. The
present paper does not independently verify its full construction or
assert a later change to Clay's official status.

The mathematical objects overlap: nonlinear amplification, viscosity,
scale, phase and residual corrections. The quantified questions differ.
The smooth-flow program asks what can be controlled when the force
vanishes; the external construction describes what can happen with a
deliberately supplied force. The forced problem is allowed to have a
very bad day without proving that the unforced problem must join it.

Given supplied fields, the signed ledger can record the following
channels.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.3030}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.6970}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{External object}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Ledger channel}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Velocity and pressure & input carriers u,p \\
Smooth external force & f, curl(f), F\_omega+, F\_omega- \\
Vorticity amplification & q, A+, A-stretch \\
Viscous action & nu D \\
Shrinking scales & address scale and localization witness \\
Oscillatory phases & phase/orientation address \\
Residual corrections & force provenance and transfer/commutator
record \\
Bounded kinetic energy & separate kinetic-energy observable \\
Unbounded velocity & separately supplied singularity observable \\
\end{longtable}

Omission of this paper's terminology from another publication says
nothing about what its authors can calculate. Conversely, this ledger's
ability to organize supplied quantities does not recreate a 166-page
construction.

\subsubsection{8.1 The executed rescaling
subset}\label{the-executed-rescaling-subset}

The admitted F5 input uses the viscosity rescaling in {[}3, equation
(10.22), printed page 124{]}. Its transformation is

\[u_{\nu}(x,t) = \sqrt{\nu}\, u_{1}\left( x/\sqrt{\nu},t \right),\quad\quad p_{\nu}(x,t) = \nu p_{1}\left( x/\sqrt{\nu},t \right),\quad\quad f_{\nu}(x,t) = \sqrt{\nu}\, f_{1}\left( x/\sqrt{\nu},t \right).\]

The parameter \(\nu > 0\) is fixed viscosity; time is unchanged. R3
symbolically checks fourteen relations, including chain rules, the
transformed momentum equation, the volume Jacobian and positive-scaling
sign splits. With the transformed integration domain, the recorded
enstrophy and ledger channels scale as \(\nu^{3/2}\), dissipation D as
\(\nu^{1/2}\), and kinetic energy as \(\nu^{5/2}\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.3030}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.6970}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Quantity group}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Evidence state}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Supplied scaling relations and source locator & Source-pinned input \\
Chain rules, scaling factors and ledger relations & Fourteen exact
symbolic checks passed \\
Absolute external u, p and f & Not computed \\
Absolute channel values and address transfers & Not computed \\
Full external construction or independent blowup proof & Not performed
or claimed \\
\end{longtable}

The retained source-admission record checked the theorem statement and
rescaling locator for the earlier execution work. This is verification
of the cited scope and formula, not independent validation of the full
preprint proof.

The force channel can therefore be mapped without claiming that the
missing absolute fields have been computed. Scaling exponents tell us
how an admitted field would transform; they do not supply the field
itself.

\subsection{9. Discussion: what the framework contributes and what it
still
owes}\label{discussion-what-the-framework-contributes-and-what-it-still-owes}

The contribution is an explicit account of vorticity growth whose terms
remain identifiable through local algebra, spatial localization and a
bounded executable score. The force term has a sign, transfer has a
destination, and every computation carries its input and source binding.
The historical corridor remains available as a semantic replay; R3 adds
actual field operations for the declared symbolic carrier.

That organization matters because global regularity asks for more than a
sum that balances. Tao's discussion of supercriticality {[}10{]}
explains why energy information weakens at finer scales. Constantin's
cutoff warning {[}8{]} reaches the same difficulty from the
approximation side. Repeating a local identity at more addresses does
not by itself control the defect in passing to the limit.

Figure 4 compares two controllers in a reduced synthetic pump model. Its
traces are regenerated from the preserved executable controller, rather
than inferred from an image. These calculated outputs are not hardware
measurements and do not enter the regularity argument.

\includegraphics[page=4,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{Navier_Stokes_Figures.pdf}

Figure 4. FE6B flow-controller model comparison. Rust: independent PI
comparator; teal: signed NS ANEA controller. Solid: flow (L/min, left
axis); dashed: pressure (kPa, right axis). Requested flow 400 L/min;
peak restriction parameter 0.65; timestep 0.002 s; window 4.798--5.298
s. The PI implementation references a MathWorks method but does not run
a MathWorks product. Source and numerical series: companion
evidence/NS\_FLOW\_CONTROLLER.html and figure4-data.json.

The next analytic steps are concrete: place the signed channels in a
Galerkin or Littlewood--Paley setting; compute the associated
commutator; seek depletion or coercivity uniform in resolution; and test
the resulting estimate against a classical continuation criterion. The
mountain is visible. The rocks still matter.

\subsection{10. Methodological note on human-AI
work}\label{methodological-note-on-human-ai-work}

This work was developed through iterative human--AI collaboration. AI
assisted with literature retrieval, finite calculations, comparison of
formulations, counterquestions, source reconciliation and manuscript
preparation. Mathematical responsibility remains human. The record
distinguishes definitions from theorems, finite checks from continuum
conclusions, and imported statements from results derived here.

A generated sentence does not become evidence by arriving in
mathematical notation. Computation is useful when its input, operation
and returned result can be inspected; prose is useful when it lets
another reader follow the same distinction. The formulas, execution
records and reproduction instructions are supplied for that purpose.

AI is a kite. Imagination creates lift; the human hand supplies the
tension that gives flight direction.

The retained Lean record, the R3 symbolic tests and the historical
corridor have different proof weight. No new kernel run or fresh full
external-proof replay is claimed by this rewrite.

\subsection{11. References}\label{references}

The numbering and bibliographic metadata below retain the locked NS ANEA
V2 reference set. Historical access dates remain historical. Source
descriptions identify the role and status recorded in that edition; the
evidence register separately identifies what was checked for the present
integration.

{[}1{]} C. L. Fefferman, ``Existence and Smoothness of the Navier-Stokes
Equation,'' in The Millennium Prize Problems, Clay Mathematics Institute
/ American Mathematical Society, official problem description.

{[}2{]} Clay Mathematics Institute, ``The Millennium Prize Problems''
and ``Navier-Stokes Equation,'' current status pages, accessed 11
September 2026.

{[}3{]} OpenAI, ``Finite Time Blowup for Navier-Stokes,'' preprint, 8
September 2026, 166 pp.; accompanied by a Lean formalization. Theorem
1.1 constructs smooth compactly supported forcing and finite-time
unbounded velocity from zero initial velocity with bounded kinetic
energy. Retained comparison locator: equation (10.22), printed page 124.
\path{https://cdn.openai.com/pdf/32d9f210-8b73-45e0-91bc-82a30aef8a9a/navier-stokes.pdf}

{[}4{]} T. Tao, ``254A, Notes 3: Local well-posedness for the Euler
equations,'' What's New, 9 October 2018. Expository source for the
quoted observation about vortex stretching.

{[}5{]} P. Constantin and C. Fefferman, ``Direction of Vorticity and the
Problem of Global Regularity for the Navier-Stokes Equations,'' Indiana
University Mathematics Journal 42 (1993), no. 3, 775-789. DOI:
10.1512/iumj.1993.42.42034.

{[}6{]} J. T. Beale, T. Kato, and A. Majda, ``Remarks on the Breakdown
of Smooth Solutions for the 3-D Euler Equations,'' Communications in
Mathematical Physics 94 (1984), 61-66. DOI: 10.1007/BF01212349.

{[}7{]} J. Leray, ``Sur le mouvement d'un liquide visqueux emplissant
l'espace,'' Acta Mathematica 63 (1934), 193-248. DOI:
10.1007/BF02547354.

{[}8{]} P. Constantin, ``Near Identity Transformations for the
Navier-Stokes Equations,'' 2002 manuscript. Used here for the quoted
observation that the mathematical theory remains incomplete and requires
cut-offs.

{[}9{]} T. Kato, ``Strong Lᵖ-Solutions of the Navier-Stokes Equation in
Rᵐ, with Applications to Weak Solutions,'' Mathematische Zeitschrift 187
(1984), 471-480. DOI: 10.1007/BF01174182.

{[}10{]} T. Tao, ``Why global regularity for Navier-Stokes is hard,''
What's New, 18 March 2007. Includes the quoted Klainerman observation
and an exposition of supercriticality.

{[}11{]} J. Serrin, ``On the Interior Regularity of Weak Solutions of
the Navier-Stokes Equations,'' Archive for Rational Mechanics and
Analysis 9 (1962), 187-195. DOI: 10.1007/BF00253344.

{[}12{]} L. Escauriaza, G. Seregin, and V. Šverák, ``L³,∞-Solutions of
the Navier-Stokes Equations and Backward Uniqueness,'' Russian
Mathematical Surveys 58 (2003), no. 2, 211-250. DOI:
10.1070/RM2003V058N02ABEH000609.

{[}13{]} C. Foias and R. Temam, ``Gevrey Class Regularity for the
Solutions of the Navier-Stokes Equations,'' Journal of Functional
Analysis 87 (1989), no. 2, 359-369. DOI: 10.1016/0022-1236(89)90015-3.

{[}14{]} L. Caffarelli, R. Kohn, and L. Nirenberg, ``Partial Regularity
of Suitable Weak Solutions of the Navier-Stokes Equations,''
Communications on Pure and Applied Mathematics 35 (1982), no. 6,
771-831. DOI: 10.1002/cpa.3160350604.

{[}15{]} Oden Institute for Computational Engineering and Sciences,
``Caffarelli explains role in understanding Navier-Stokes Equations,''
interview/news feature quoting Luis Caffarelli, 2015.

\subsection{Appendix A. Formula progression and evidence
crosswalk}\label{appendix-a.-formula-progression-and-evidence-crosswalk}

The progression is classical PDE → addressed ledger → local identity →
finite execution → open analytic promotion. It replaces the locked
paper's standalone unforced formula insert with an integrated formula
summary and the retained F01--F18 execution map. The order below follows
causal execution: F04 compares energy only after the signed channels
have been assembled.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1970}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.6818}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1212}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Formula / Frame}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Definition or operation}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Section}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
F01 / 0 & ∂ₜu + (u·∇)u = −∇p + νΔu + f; ∇·u = 0 & §1, 6.3 \\
F02 / 1 & ω = curl u; S = (∇u + ∇uᵀ)/2; q = ωᵀSω & §2, 6.2 \\
F03 / 2 & ∂ₜω + (u·∇)ω = (ω·∇)u + νΔω + curl f & §2 \\
F05 / 3 & A⁺ = ∫max(q,0); A⁻stretch = ∫max(−q,0); D =
∫\textbar∇ω\textbar² & §3 \\
F06 / 4 & Fω = ∫ω·curl f & §3 \\
F07 / 5 & Fω⁺ = max(Fω,0); Fω⁻ = max(−Fω,0); Fω = Fω⁺ − Fω⁻ & §3 \\
F08 / 6 & ΔAf = A⁺ − A⁻stretch − νD + Fω⁺ − Fω⁻ & §3 \\
F09 / 7 & ΔAf⁺ = max(ΔAf,0); ΔAf⁻ = max(−ΔAf,0) & §5 \\
F10 / 8 & A⁺ + Fω⁺ + ΔAf⁻ = A⁻stretch + νD + Fω⁻ + ΔAf⁺ & §5 \\
F04 / 9 & E = ½∫\textbar ω\textbar²; E′ = A⁺ − A⁻stretch − νD + Fω & §3,
6.5 \\
F11 / 10 & f = 0 ⇒ curl f = 0 ⇒ Fω⁺ = Fω⁻ = 0 & §5 \\
F12 / 11 & Fω⁺ = Fω⁻ = 0 ⇒ ΔAf = A⁺ − A⁻stretch − νD & §5 \\
F13 / 12 & α = (N, x, phase, orientation, scale) & §4 \\
F14 / 13 & Eα = ½∫χα\textbar ω\textbar²; Lα =
½∫(∂ₜχα+u·∇χα+νΔχα)\textbar ω\textbar² & §4.1 \\
F15 / 14 & ΔAf(α) = A⁺α − A⁻stretch,α − νDα + Fω,α + Cα & §4.1 \\
F16 / 15 & Cα = 0 ⇒ transfer-free addressed ledger & §4.1, 6.5 \\
F17 / 16 & Other channels fixed: Fω ≠ 0 ⇒ ΔAf ≠ ΔAf − Fω & §6.6 \\
F18 / 17 & uν=√ν u₁(x/√ν,t); pν=νp₁(x/√ν,t); fν=√ν f₁(x/√ν,t) & §8.1 \\
\end{longtable}

The historical companion JSON is listed in the archived manifest. It
records per-fixture frame checksums, operation types, source
definitions, hypotheses and verification scope. The four-component
explanation is in §6.4. The archive retrieval instructions below
identify the historical package; its execution claims have not been
rerun for this edition.

\subsection{Appendix B. Reproduction and
assumptions}\label{appendix-b.-reproduction-and-assumptions}

Historical R3 reproduction requires the archived rewrite packet in
TRYX-Relay/TRYX-MATHIC at commit
\path{31d46ba2fdc404ace23cd7b59b8d46785b484b61}. Retrieve
archive/navier-stokes/version-2/paper-rewrite/260920/NS\_ANEA\_FULL\_REWRITE\_PACKET\_260920.zip
and its sibling MANIFEST.json. Repository access is required. The
companion evidence/ARCHIVED\_R3\_MANIFEST.json records the original
per-file SHA-256 values, including mathic/field\_score.py and
mathic/inputs/F4.json. Verify the extracted files before execution. Use
the archived requirements.txt; the historical environment specifies
Python 3.12 and SymPy 1.14.0. From the extracted mathic directory:

\begin{verbatim}
python field_score.py inputs/F4.json /tmp/F4.json
python validate_performance.py field field-score.json \
  /tmp/F4.json --input inputs/F4.json
python validate_performance.py receipt receipt-score.json \
  receipt-results/F4.json
\end{verbatim}

The field validator executes the admitted input afresh. The receipt
validator verifies the bounded projection score and its nested digests.
Their scopes are distinct. The regression suite is
test\_field\_score.py; run it in a working copy because it regenerates
new score and performance records. Historical fixture and Lean results
are retained rather than automatically replayed for a typesetting
change.

Source admission uses pinned bodies, versions and hashes. Canonical
semantic JSON uses sorted keys and compact UTF-8 encoding; exact
expressions are strings. Each checksum omits only its own field while
preserving nested digests. The complete transcript binds component
receipts, braid, input and terminal state. SHA-256 detects mismatched
bytes under the declared source trust; it is not a digital signature or
proof of a PDE theorem.

The archived manifest lists the declared inputs, seven R3 performances,
field-conformance-tests.json, field-chart-checks.json, scalar
build/axiom logs and source records. These are historical reported
results; neither the R3 suite nor Lean was rerun for this edition. The
companion bundle provides the retrieved manifest and the separately
verified controller source and figure data. It does not redistribute the
full historical R3 packet. A nonzero-stretching fixture and the
resolution-uniform estimate remain open validation and analytic tasks.

For the global ledger, assume smoothness, incompressibility, sufficient
integrability and the declared periodic or vanishing-flux setting. The
force channel requires the displayed curl and pairing. For the spatial
ledger, assume a smooth weight and the integrations by parts used in
§4.1. Nonnegative weights are used when interpreting weighted channel
parts as nonnegative, and a partition of unity is required for the
implemented reconstruction. For the F5 scaling, viscosity is positive
and the integration domain is transformed consistently. Regularity
promotion additionally requires an independently proved uniform estimate
and a justified continuum passage.

The retained H01--H17 source hypotheses and formula provenance remain in
the accompanying MATHIC source. The interface accepts only its declared
grammar and carrier. Neither syntax admission nor a digest supplies
missing analytic assumptions.

\subsection{Reference activation
index}\label{reference-activation-index}

\textbf{{[}1{]}--{[}3{]} --- §§1 and 8.} Official problem boundary and
forced-construction comparison.

\textbf{{[}4{]}--{[}6{]} --- §2.} Stretching, geometric depletion and
Euler breakdown analogy.

\textbf{{[}7{]}--{[}8{]} --- §§3 and 4.1.} Weak-energy baseline and
approximation caution.

\textbf{{[}9{]} --- §4.} Function-space precision and strong-solution
context.

\textbf{{[}10{]}--{[}15{]} --- §7.} Scale difficulty, regularity
criteria, partial regularity and commentary.

\subsection{Claim map}\label{claim-map}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.3030}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.6970}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Statement}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Status and location}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Unforced and forced One-Tension & Exact scalar identities, proved in §5;
retained scalar Lean evidence \\
Global forced enstrophy account & Derived under the stated smoothness
and boundary assumptions, §3 \\
Physical-space addressed balance & Transfer retained under stated
assumptions, §4.1 \\
Historical calibration and corridor & Retained finite record, §6.1 \\
R3 exact field execution & Declared periodic fixtures and fresh F4 time
input, §6 \\
External viscosity rescaling & Fourteen symbolic relations checked in
the admitted subset, §8.1 \\
Full external singular construction & Not replayed or independently
proved here \\
Uniform Action Control & Open, §7 \\
Global three-dimensional unforced regularity & Open; no theorem
promotion from the finite evidence \\
\end{longtable}

\subsection{Manuscript status}\label{manuscript-status}

Locked edition 1.1, 5 October 2026, succeeding the 20 September 2026
rewrite. This edition corrects equation rendering, vorticity wording,
figure numbering, figure provenance and reproduction instructions. It
preserves the accepted splash artwork and previous locked publications.
The signed accounting identities are established under the stated
assumptions; historical execution claims retain their original scope.
Nonzero-stretching execution coverage and the uniform analytic estimate
remain open.

\end{document}